\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=27mm,top=27mm,bottom=27mm,headheight=14pt,headsep=7mm,footskip=13mm]{geometry}
\usepackage{microtype,graphicx,xcolor}
\definecolor{ink}{HTML}{152F40}
\definecolor{sea}{HTML}{006258}
\usepackage[unicode,bookmarksnumbered,colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea]{hyperref}
\hypersetup{pdftitle={Sharp smoothing and critical logarithms in degenerate switching diffusion},
 pdfauthor={Ahmet Duman},pdfsubject={Analysis of cooperative parabolic systems}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\R}{\mathbb{R}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\F}{\mathcal F}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\op}{\mathcal N}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\vsp}{\vspace{.6em}}
\begin{document}
\thispagestyle{plain}
\noindent{\color{ink}\LARGE\bfseries Sharp smoothing and critical logarithms\\[2pt]
in degenerate switching diffusion\par}
\vspace{10pt}
\noindent{\large Ahmet Duman}\par
\vspace{8pt}
\noindent{\color{sea}\rule{\linewidth}{.8pt}}\par
\vsp
\noindent\textbf{Abstract.}
We study finite sequences of cooperative parabolic systems with possibly
singular diffusion matrices. When does the evolution from one initial
component to one final component map \(L^p\) boundedly into
\(L^\infty\)? For each intersection \(E\) of diffusion kernels, count the
fewest visits to states that diffuse on \(E\) along a route that can
wait without diffusing on \(E\) in every phase. Boundedness holds
exactly when this count exceeds \(\dim E/(2p)\) for every nonzero
intersection, including the ambient space. We determine the sharp power
and logarithmic growth of the norm as an initial Gaussian smoothing
vanishes. The logarithmic exponent depends on which nested critical
costs a single route can attain. In a five-state example one added
transition preserves all cost matrices but changes a logarithm into
its square. The proof reduces arbitrarily long walks to finitely many
marked routes and compares Gaussian mixture norms with weighted
determinant integrals. The results hold for real \(1\le p<\infty\)
on Euclidean space and the unit flat torus, with bounded measurable
reaction rates uniformly positive on active transitions.

\vsp
\par

\section{A peak that changes carriers}\label{sec:intro}

Suppose that two substances \(A\) and \(B\) interconvert. Until time one,
only \(A\) diffuses. From time one to time two, only \(B\) diffuses.
Both substances have a full unit of mobility, yet a peak initially in
\(B\) can pass to \(A\) near the changeover and experience almost no
diffusion. How much of the peak survives?

Take unit diffusivity when mobile and both conversion rates equal
to one, with diagonal reaction rates \(-1\). Among the paths with exactly one conversion, those that jump at
\(1-h\) or \(1+h\) accumulate heat time \(h\) (Figure~\ref{fig:pair}).
Their combined weight is \(2e^{-2}\dd h\) for \(0<h<1\). On the Euclidean plane these paths alone contribute at the center
of a unit point source the integral
\[
     2e^{-2}\int_0^1 \frac{\dd h}{4\pi h}.
\]
This divergence is visible on a neighborhood. At distance \(r<1\),
restrict to \(r^2\le h\le1\), where the extra Gaussian factor is at
least \(e^{-1/4}\). The density thus grows at least logarithmically
as \(r\downarrow0\). An exactly timed jump has probability zero.
A second changeover makes the full response bounded in the plane,
even after all conversion paths are included. With \(m\) alternating
changeovers in dimension \(N\), the sharp \(L^p\) to \(L^\infty\)
condition for the full system is \(2pm>N\). Individual entries can
smooth sooner.

\begin{figure}[t]
\centering
\includegraphics[width=.96\linewidth]{figures/switch.pdf}
\caption{Two routes from \(B\) to \(A\). Time runs horizontally. The
dark line follows the state, and the orange segment records the only time
spent diffusing. In each case its length is \(h\). The dashed line marks
the change of diffusivities.}\label{fig:pair}
\end{figure}

In larger systems, different routes can preserve different directions.
On a given subspace, each visit that must be short costs one power
of a small time scale. Each unspread direction contributes a competing
factor from the height of a Gaussian.

How fast does the largest output grow if the input first diffuses
in all directions for a time \(\eps\downarrow0\)?
Theorem~\ref{thm:rate} shows that individual subspace costs fix the
power of \(1/\eps\). The power of the logarithm also depends on which
minima coexist along one route. One added transition changes the latter
even in a mass-conserving system (Section~\ref{sec:fork}).

\subsection{Relation to earlier work}

Switching representations for coupled systems are classical
\cite{baran}. In uniformly elliptic components with additional jumps,
Chen and Meng~\cite[Theorem 1.5, (1.27)]{chen} obtain two-sided
comparisons for nonnegative harmonic functions. A shortest path of
\(m\) transitions enters with a factor of order \(r^{2m}\) on a ball
of radius \(r\). We count mobile visits, including repeated endpoints,
for a fixed elapsed time. A route must also be able to wait in each
phase. Addona, Lorenzi and Porfido~\cite[preprint, Hypotheses 2.1(ii)]{alp}
study parabolic kernel bounds with a positive lower ellipticity bound
in each equation. The smooth-density result of Hu, Nualart, Sun and
Xie~\cite[preprint, Theorem 4.7]{hu} assumes a uniform H\"ormander
condition in the regimes. Constant rank-deficient fields with zero
drift fall outside that condition. For a different question, Fellner, Prager and
Tang~\cite[preprint, Theorem 1.3]{fpt} prove weighted \(L^2\)
equilibration in bounded domains even with immobile species. Such
decay is compatible with a no-jump atom in the diagonal kernel of
an immobile state at every finite time.

For a finite Markov chain, Sericola~\cite[Theorem 3.3, (4)]{sericola}
gives the joint law of occupation time and final state, with a
multivariate version in~\cite[Theorem 4.3]{sericola}. In particular
the power for small accumulated heat at fixed elapsed time with one
stationary set and one positive diffusivity
in Proposition~\ref{prop:heat} follows from that formula. We explain
the deduction in Section~\ref{sec:scalar}. Related tools include joint
local-time densities~\cite{brydges} and transforms for time-dependent
Markov rewards~\cite[preprint, Theorem 6.1]{bas}. Gaussian mixtures
conditioned on the final state already occur in moving--resting
models~\cite{pozd}. For one increment, the Gaussian observation error
in Hu et al.~\cite[preprint, Sec.~3]{hume} gives exactly the initial
regularization used here in the homogeneous two-state isotropic case.

For a fixed walk there are close precedents in potential theory.
Integer powers admit Gaussian product expansions, as for finite
mixtures in~\cite[Lemma 6]{nielsen}. For real exponents,
Lemma~\ref{lem:shell} gives a direct determinant comparison with
constants uniform in the matrices on \(\R^N\). We also show how to
recover it from positive-cone estimates, and relate the supremum
case to additive Brownian fields. Multiparameter energy estimates
for product Riesz potentials are treated in~\cite[Theorem 1]{sjodin}.

The subsequent power counting uses established ideas. Subspace tests,
Newton polytopes and ordered sectors occur in
\cite{terrin,berkesch,borinsky,panzer}. Compatible logarithmic
directions occur in~\cite[preprint, pp.~3--4]{arkani}.
Kosta and Windisch~\cite[preprint, Corollary 4.4]{kw} compute
multiplicity via critical intersections in a flag for products of
real linear forms. Here the sector calculation applies to a particular
marked walk. Passing to the full evolution requires control of the
infinite walk sum and identification of precisely those flags that
one directed route can realize. The example in Section~\ref{sec:fork}
shows why separate subspace minima cannot replace this last step.

\section{The finite test and the sharp rate}\label{sec:statements}

Let \(X=\R^N\) or \(\T^N=\R^N/\mathbb Z^N\), with Lebesgue measure
and with volume one on the torus. There are \(d\) states and \(L\) successive
phases of fixed durations \(T_\ell>0\). In phase \(\ell\) the equations are
\begin{equation}\label{eq:system}
 \partial_t u_j=\nabla\cdot(D_{\ell j}\nabla u_j)
               +\sum_{i=1}^d Q_{ji}(t,x)u_i,\qquad 1\le j\le d.
\end{equation}
Each \(D_{\ell j}\) is a constant real symmetric positive semidefinite
matrix. The coefficients of \(Q\) are bounded and jointly measurable.
The diagonal may have either sign. On each phase, every off-diagonal entry
is either zero almost everywhere or bounded below almost everywhere by
a positive constant. In the latter case draw the directed edge \(i\to j\).
All constants in the estimates may depend on the fixed system and on
\(p\). We impose no uniformity as a phase shrinks or a positive eigenvalue
tends to zero.

Fix input \(a\) and output \(b\). Write \(U_{ba} f\) for component \(b\)
of the final mild solution starting with \(f\) in component \(a\) and
zero elsewhere. A \emph{route} is a finite directed walk in each phase,
starting at \(a\), ending at \(b\), and retaining the state across each
phase boundary. A walk with no edges has one visit. A boundary state
has a visit in each adjacent phase, and repeated visits count separately.
If no route exists, \(U_{ba}=0\). Unless otherwise specified, we treat
reachable pairs.

\paragraph{Where a route can wait.}
Let \(\F\) be the family of distinct intersections of the kernels of the
\(D_{\ell j}\), including the empty intersection \(\R^N\), and adjoin
\(\{0\}\). For \(E\in\F\), a visit is \emph{frozen on \(E\)} if
\(E\subseteq\ker D_{\ell j}\). Otherwise it is \emph{mobile on \(E\)}.
Even motion in just one direction of \(E\) makes a visit mobile.
A route is eligible for \(E\) if it has at least one frozen visit in
every phase. This allows the route to spend nearly the full duration
of each phase in states that do not spread the peak on \(E\). Put
\begin{equation}\label{eq:cost}
 c(E)=\min_{\pi\ \mathrm{eligible\ for}\ E}
     \#\{\text{mobile visits on }E\text{ along }\pi\},
 \qquad \min\varnothing=+\infty.
\end{equation}
In particular \(c(0)=0\). The dependence on \(b,a\) is implicit.

\begin{theorem}[Smoothing criterion]\label{thm:test}
For \(1\le p<\infty\),
\begin{equation}\label{eq:test}
 U_{ba}:L^p(X)\longrightarrow L^\infty(X)\ \text{is bounded}
 \quad\Longleftrightarrow\quad
 2p\,c(E)>\dim E\quad\text{for every }E\in\F\setminus\{0\}.
\end{equation}
Equality for even one nonzero space precludes boundedness.
\end{theorem}

Replacing a nonzero subspace by the intersection of all diffusion
kernels containing it preserves every mobility label and can only
increase its dimension. This explains the finite list. At most \(N-1\)
strict dimension drops are needed for a nonzero intersection. Thus the
number of nonzero tests is at most
\(\sum_{j=0}^{N-1}\binom{Ld}{j}\), with the usual zero convention.

\paragraph{How a regularized peak grows.}
Let \(P_\eps=\exp(\eps\Delta)\) and set
\[
 \op_p(\eps)=\norm{U_{ba}P_\eps}_{L^p(X)\to L^\infty(X)},\qquad
 B(E)=\frac{\dim E}{2p}-c(E),\qquad B=\max_{E\in\F}B(E).
\]
The zero space ensures \(B\ge0\). A chain
\(E_1\supsetneq\cdots\supsetneq E_m\) of maximizing spaces is
\emph{compatible} if a single route is eligible and attains \(c(E_i)\)
for every member. Write \(M\) for the maximum length of such a chain,
counting spaces. A singleton always exists. When \(B=0\) a longest chain
ends in the zero space.

\begin{theorem}[Growth at finite resolution]\label{thm:rate}
For a reachable pair and \(1\le p<\infty\), as \(\eps\downarrow0\),
\begin{equation}\label{eq:rate}
 \boxed{\quad
 \op_p(\eps)\asymp
 \eps^{-B}\bigl(1+\log(1/\eps)\bigr)^{(M-1)\theta_p},\qquad
 \theta_p=
 \begin{cases}
 1,&p=1,\\
 1-1/p,&1<p<\infty .
 \end{cases}\quad}
\end{equation}
The two comparison constants are strictly positive and independent of
\(\eps\). Here \(\eps\) is heat time, so the smoothing length is of
order \(\sqrt{\eps}\).
\end{theorem}

For \(p=1\) all the relevant densities peak together at the origin in
the Euclidean comparison problem. Their heights add. For \(1<p<\infty\)
the conjugate norm takes spatial volume into account. Distinct scales
combine by a sum of powers, which accounts for the factor \(1-1/p\).

\begin{proof}[Deduction of Theorem~\ref{thm:test} from Theorem~\ref{thm:rate}]
The evolution is bounded on \(L^p\) by the convergent integral series
described below. Since \(P_\eps\) is contractive and converges strongly
to the identity on \(L^p\), the desired bound is equivalent to uniform
boundedness of \(\op_p(\eps)\) near zero. For the reverse implication,
pass to an almost everywhere convergent subsequence of \(U_{ba}P_\eps f\)
for each \(f\). Uniform boundedness in~\eqref{eq:rate} means \(B=0\)
and \(M=1\). A nonzero space with zero deficit when \(B=0\) forms a
compatible pair with \(\{0\}\). Thus the zero space must be the unique
maximizer, exactly~\eqref{eq:test}.
\end{proof}

\subsection{Computation by shortest paths}\label{sec:algorithm}
For fixed \(E\), give each state two copies, recording whether a frozen
visit has occurred in the current phase. Initialize the flag with the
first state and charge its mobility. Along an edge charge the mobility
of the arrival and update the flag by logical disjunction. Only exits
with the flag set are admissible. At the next phase keep the state,
restart the flag and charge the new initial visit. Shortest paths on
these finite graphs give \(c(E)\). All edge costs are zero or one.
Equivalently, combine the phase cost matrices by
\[
 (C_2\odot C_1)_{ba}=\min_i\{(C_2)_{bi}+(C_1)_{ia}\}.
\]
A walk with no jumps is charged only for its initial visit. A mobile state
that is both the input and the output of a phase may need to leave
and return, paying twice.

For a nested chain of maximizers, run the same algorithm using the
frozen flag for its largest space and charging the sum of the mobility
indicators over the chain at each visit. Eligibility for the largest
implies eligibility for the rest. The resulting minimum is at least
\(\sum_i c(E_i)\), with equality exactly for a compatible chain. This
computes \(M\) by a finite search. The procedure assumes exact ranks
and containments. Nearly coincident kernels can be numerically difficult
to distinguish.

\section{From walks to a finite family of kernels}\label{sec:walks}

We prove Theorem~\ref{thm:rate} in three steps. We first control the
sum over all walks by finitely many integrals. We next estimate each
integral at all resolutions. Finally we identify the exponents in terms
of the graph, including the requirement that one route attain all costs
in a chain.

\subsection{Positive comparisons and the walk expansion}

Write \(g_W\) for the centered Gaussian probability measure of covariance
\(2W\), periodized when \(X=\T^N\). This convention includes \(g_0\),
the unit mass at zero. The measures convolve by addition of their
matrices. For \(W>0\) the Euclidean density is
\[
 g_W(x)=(4\pi)^{-N/2}(\det W)^{-1/2}
             \exp\bigl(-x^{\mathsf T}W^{-1}x/4\bigr).
\]
If \(0<\alpha H\le W\le\gamma H\) in quadratic form order, then
\begin{equation}\label{eq:bracket}
 (\alpha/\gamma)^{N/2}g_{\alpha H}\le g_W
                    \le(\gamma/\alpha)^{N/2}g_{\gamma H}.
\end{equation}
This follows by bounding the determinant and the exponent separately.
Summation over translates gives the same inequalities on the torus.

Let \(q\) be conjugate to \(p\), with \(q=\infty\) at \(p=1\).
For a positive convolution kernel \(K\in L^q\) its \(L^p\) to
\(L^\infty\) norm equals \(\norm K_q\). Indeed translations of the
input are continuous in \(L^p\), so the convolution has a continuous
representative. Evaluation at zero and \(L^p\) duality give the lower
bound. Nonnegative inputs suffice for any positive operator by
\(|Uf|\le U|f|\).

In a phase the free evolution is diagonal convolution with
\(g_{tD_{\ell j}}\), a strongly continuous contraction on the finite
product of \(L^p\) spaces. Iterating the variation-of-constants formula
with multiplication by \(Q(t,\cdot)\) gives time-ordered integrals.
The terms with \(n\) multiplications are bounded in operator norm by
\((C T_\ell)^n/n!\). The integrals on each input are well defined by
joint measurability, boundedness and separability of \(L^p\).
In detail, for fixed \(f\) the map \(t\mapsto Q(t,\cdot)f\)
is strongly measurable by the product-space \(L^p\) identification
on finite time intervals. Approximation by simple functions and
the uniform multiplier bound give the same conclusion on strongly
measurable inputs depending on the integration variables. Convolution
by any probability measure \(\mu\) respects equivalence classes, since
for a Borel null set \(Z\) containing any given exceptional set,
\(\int_X\int_X {\bf1}_Z(x-y)\dd\mu(y)\dd x=0\).
This constructs the unique mild evolution, by iteration also for the
difference of any two solutions.

Adding a common constant to the diagonal of \(Q\) multiplies the
evolution by a scalar exponential. Make all entries nonnegative this
way. Each term in the series now respects entrywise order on
nonnegative inputs. Choose common Borel representatives off null sets and bound the
shifted coefficients above and below by constant matrices in each phase with the prescribed edges,
and remove the shift. Thus it suffices to prove the same rate for
any phasewise constant choice of the rates. This comparison takes place
in \(L^p\), even when the free Gaussian measures are singular.

For constant rates absorb the diagonal in the free evolution and expand
only the off-diagonal terms. A route \(\pi\) with \(n\) visits has dwell
times \(s_v\ge0\), summing to \(T_\ell\) in each phase. In a product
of such simplexes, written \(\Sigma_\pi\), eliminate any one dwell time
per phase and use Lebesgue measure in the remaining coordinates. This
is exactly the measure from the ordered jump times, with unit Jacobian.
For a visit \(v\) let \(D_v\) and \(Q_{vv}\) denote its diffusion and
diagonal rate in that phase. The kernel after initial regularization is
\begin{align}
 K_\eps&=\sum_\pi\int_{\Sigma_\pi}w_\pi(s)
               g_{\eps I+\sum_v s_vD_v}\dd s,\label{eq:walk}\\
 w_\pi(s)&=\exp\Big(\sum_v s_vQ_{vv}\Big)
          \prod_{\text{jumps }i\to j} Q_{ji}.\notag
\end{align}
The product uses the appropriate phase for each jump. We have
\(C^{-n}\le w_\pi(s)\le C^n\) for some fixed \(C\ge1\). The total
mass is finite, and for fixed \(\eps>0\) convolution with \(g_{\eps I}\)
makes the series convergent also in \(L^q\).

\subsection{Why long walks do not change the order}

Mark one visit, called a pivot, in each phase. Retain the marked routes
for which the walk up to the pivot and the walk from the pivot are
separately simple in each phase. These two parts may share states.
The family \(\mathcal P\) is finite since each route has at most
\(n_0=L(2d-1)\) visits. For \(\pi\in\mathcal P\) let \(A\) be the sum
of the pivot matrices and list the remaining matrices with multiplicity
as \(D_1,\ldots,D_k\). For \(t>0\) define
\begin{equation}\label{eq:box}
 K_{\pi,\eps}^{t}=\int_{[0,1]^k}
      g_{t(\eps I+A+\sum_{i=1}^k x_iD_i)}\dd x .
\end{equation}
When \(k=0\) this means a single Gaussian.

\begin{lemma}[Finite reduction]\label{lem:finite}
There are fixed \(t_-,t_+>0\) such that
\[
 \max_{\pi\in\mathcal P}\norm{K_{\pi,\eps}^{t_-}}_q
 \ \lesssim\ \op_p(\eps)\ \lesssim\
 \max_{\pi\in\mathcal P}\norm{K_{\pi,\eps}^{t_+}}_q .
\]
All implicit constants here and below are independent of
\(0<\eps\le1\).
\end{lemma}

\begin{proof}
For the lower bound use any one marked route in the lower comparison
evolution. Restrict every nonpivot dwell to \([0,\tau]\), with
\(\tau>0\) small enough that every pivot has at least half its phase
duration left, uniformly for \(n\le n_0\). Put \(s_i=\tau x_i\).
The covariance parameter is comparable in quadratic form order to
the one in~\eqref{eq:box} at \(t=1\). Use~\eqref{eq:bracket}, the
positive weight bound and the Jacobian \(\tau^k\).

For the upper bound mark a longest dwell in each phase of an arbitrary
route with \(n\) visits. In that phase the marked duration is at least
\(T_\ell/n\). For each choice of marks fix a loop erasure on each side
of each mark, independent of the times and retaining the marks. In a repetition one can keep either endpoint
of the loop since they represent the same state. In particular, if the
mark repeats a boundary state one can keep the mark as that endpoint.
The resulting walk preserves the phase endpoints and lies in
\(\mathcal P\). This operation selects a subsequence of visits. It
requires no comparison of the transition weights of the two walks.

Eliminate the marked times. Replace them in the covariance parameter
\(W\) by the whole phase durations, obtaining \(W'\). On the original
region \(W\le W'\le nW\), so \(g_W\le n^{N/2}g_{W'}\).
Bound the weight by \(C^n\). Enlarge the domain of the retained nonpivot
times independently to \([0,T_\ell]\) in their respective phases.
For the \(h\) erased times \(y\) use the single simplex
\(\sum y_i\le T_*=\sum_\ell T_\ell\), \(y_i\ge0\). For fixed \(y\)
the extra covariance \(\sum y_iD_i^{\rm erased}\) now contributes a
\emph{common probability convolution} to the integral over retained
times. Its \(L^q\) norm cost is at most one. This order of integration
is important since adding diffusion need not decrease the density
pointwise.

Rescale the retained times by their phase durations. The resulting
integral without the erased times is bounded by a constant times
\(K_{\pi,\eps}^{t_+}\) by~\eqref{eq:bracket}, uniformly in the retained
route. More explicitly, if \(J\) denotes that integral and \(Y(y)\)
the erased covariance, then
\[
 \left\|\int_{\sum y_i\le T_*,\, y_i\ge0}g_{Y(y)}*J\dd y\right\|_q
 \le\frac{T_*^h}{h!}\norm J_q,\qquad h\ge n-n_0 .
\]
For a given \(n\) there are at most
\(d^n\binom{n-1}{L-1}n^L\) walks and choices of marks. Their total
prefactor is bounded by \(C_1^n n^{2L+N/2}/(\max\{0,n-n_0\})!\),
a summable sequence. The triangle
inequality and summation give the asserted upper bound.
\end{proof}

\section{Gaussian mixtures, ranks and a common route}\label{sec:scales}

\subsection{A determinant comparison for real exponents}

We first isolate the norm estimate from the rank calculation. Put
\(\nu=1/\theta_p\), so \(\nu=1\) if \(p=1\) and \(\nu=q=p/(p-1)\)
otherwise. Use \(x,y\) for mixing parameters and \(z\) for position.

\begin{lemma}[Gaussian mixture estimate]\label{lem:shell}
Let \(C=(0,1]^k\), \(W(x)=W_0+\sum_{i=1}^k x_iD_i\), where
\(W_0>0\) and the \(D_i\) are positive semidefinite. Set
\(K(z)=\int_C g_{W(x)}(z)\dd x\). For \(1\le p<\infty\),
\begin{equation}\label{eq:mixture}
 \boxed{\quad\norm K_q\asymp
 \left(\int_C
    \frac{\prod_{i=1}^k x_i^{\nu-1}}
         {(\det W(x))^{\nu/(2p)}}\dd x\right)^{1/\nu}.\quad}
\end{equation}
On \(\R^N\) the constants depend only on \(N,k,p\).
On \(\T^N\) the upper bound may also depend on an upper bound
for the operator norm of \(W(1,\ldots,1)\).
\end{lemma}

\begin{proof}
First work on \(\R^N\). For \(p=1\) evaluate at zero, where all
the Gaussians attain their maxima. For \(p>1\) put
\[
 s=q-1>0,\quad f(x)=(\det W(x))^{-1/2},\quad
 v(x)=\prod_i x_i,\qquad F(x)=v(x)f(x).
\]
Write \(\mathbb E_x\) for expectation in \(z\) with density \(g_{W(x)}\).
Since \(\nu/p=q-1\), we must show
\begin{equation}\label{eq:moment}
 \norm K_q^q=\int_C\mathbb E_x K^s\dd x
       \asymp I_s:=\int_C F(x)^s\dd x .
\end{equation}
For \(x_i/2\le y_i\le x_i\) in every coordinate,
\(W(x)/2\le W(y)\le W(x)\). On \(|W(x)^{-1/2}z|\le1\) this gives
\(K(z)\gtrsim v(x)f(x)\) by integration in \(y\). The ellipsoid has
fixed positive probability under \(\mathbb E_x\). This proves the
lower bound, and also handles the lower bound when \(k=0\).

For the upper bound let \(x\vee y\) denote the coordinatewise maximum.
The Gaussian convolution identity and
\(W(x)+W(y)\ge W(x\vee y)\) give
\begin{equation}\label{eq:pair}
 \mathbb E_x g_{W(y)}=g_{W(x)+W(y)}(0)\lesssim f(x\vee y),
 \qquad \norm{g_{W(y)}}_\infty\lesssim f(y).
\end{equation}
For each \(x\) split \(y\) into boxes \(2^{h_i}x_i\le y_i<2^{h_i+1}x_i\)
indexed by \(h\in\mathbb Z^k\), intersected with \(C\). Denote their
contributions to \(K\) by \(K_{h,x}\). Put \(h_i^\pm=\max(\pm h_i,0)\),
\(H_\pm=\sum_i h_i^\pm\) and write \(2^h x=(2^{h_i}x_i)_i\).
Each box has volume at most \(2^{H_+-H_-}v(x)\).
Extend \(F\) by zero off \(C\). Since \(f\) is decreasing in each
coordinate,~\eqref{eq:pair} gives
\[
 \mathbb E_x K_{h,x}\lesssim 2^{-H_-}F(2^{h^+}x),\qquad
 \norm{K_{h,x}}_\infty\lesssim F(2^h x).
\]
Indeed the lower corners for \(y\) and \(x\vee y\) are \(2^h x\)
and \(2^{h^+}x\), respectively. Empty boxes cause no difficulty.

If \(0<s\le1\), subadditivity and Jensen's inequality give
\[
 \int_C\mathbb E_x K^s\dd x
 \le\sum_h\int_C(\mathbb E_x K_{h,x})^s\dd x
 \lesssim I_s\sum_h2^{-sH_- -H_+}.
\]
Here and below \(\int_C F(2^h x)^s\dd x\le 2^{H_- -H_+}I_s\)
by dilation. If \(s>1\), multiply the mean bound by the supremum
bound to the power \(s-1\) and use H\"older in \(x\). This yields
\begin{align*}
 \int_C \mathbb E_x K_{h,x}^s\dd x
 &\lesssim 2^{-H_-}
    (2^{H_- -H_+}I_s)^{(s-1)/s}
    (2^{-H_+}I_s)^{1/s}\\
 &=2^{-H_+ -H_-/s} I_s .
\end{align*}
Minkowski's inequality in the joint measure \(g_{W(x)}(z)\dd z\dd x\)
now costs only the convergent sum
\(\sum_h 2^{-H_+/s-H_-/s^2}\) after taking \(s\)-th roots.
This proves~\eqref{eq:moment}, with the empty product convention
when \(k=0\).

Periodization preserves the lower bound since the \(q\)-th power
of a positive sum dominates the sum of the \(q\)-th powers, with the
supremum interpretation for \(q=\infty\). If \(W(x)\le R I\),
\(z\in[-1/2,1/2]^N\) and \(n\in\mathbb Z^N\), then
\(|z+n|\ge |n|/2\). Splitting the exponent in half gives
\[
 g_{W(x)}(z+n)\le 2^{N/2}e^{-|n|^2/(32R)}g_{2W(x)}(z+n)
\]
for the Euclidean densities. Apply the upper bound on \(\R^N\) to
the doubled matrices and sum the norms on the translated cubes.
No rationality of the subspaces is needed.
\end{proof}

\paragraph{Connections with potential estimates.}
There is a short alternative explanation of the Euclidean estimate
for \(1<q<\infty\). The positive-cone principle of Jawerth, P\'erez
and Welland~\cite{jpw}, in the form recorded by
Sickel~\cite[p.~234, (66)]{sickel}, makes the fine index immaterial
in negative-smoothness Triebel--Lizorkin norms on nonnegative
integrable functions. Apply the inhomogeneous heat characterization
\cite[(2.17)]{triebel} to \(F^{-2}_{q,1}\) and \(F^{-2}_{q,q}\).
For nonnegative Schwartz \(f\) this gives
\[
 \left\|\int_0^1 e^{t\Delta}f\dd t\right\|_q^q
 \asymp \int_0^1 t^{q-1}\norm{e^{t\Delta}f}_q^q\dd t .
\]
A linear change of variables gives the same estimate on slices
parallel to the range of \(D_i\) for heat with matrix \(D_i\).
The Jacobian cancels, and a zero matrix gives a trivial comparison.
Apply this in turn to the \(k\) commuting heat integrals acting on
\(g_{W_0}\). Since \(\norm{g_W}_q^q=C_{N,q}(\det W)^{-(q-1)/2}\),
one recovers~\eqref{eq:mixture}.

At \(p=1\) take \(W_0=\eps I\), \(\eps>0\), on \(\R^N\). Fourier inversion
at the center and \(\int_0^1 e^{-us}\dd s\asymp(1+u)^{-1}\)
for \(u\ge0\) give
\[
  \norm K_\infty\asymp
  \int_{\R^N} e^{-\eps|\xi|^2}
       \prod_{i=1}^k(1+\xi^{\mathsf T}D_i\xi)^{-1}\dd\xi .
\]
Monotone convergence gives the test for uniform boundedness
by setting \(\eps=0\) in the integral. For \(k\ge1\), its finiteness is exactly
the test for square-integrable local times of the additive field
formed by summing \(k\) independent Brownian motions with covariance
matrices \(2D_i\) at time one~\cite[Theorem 1.3]{kxz}. Their real
exponents satisfy condition (1.3) of that work.

\subsection{Ordered scales and determinant powers}

Apply Lemma~\ref{lem:shell} to~\eqref{eq:box}, absorbing the fixed
\(t\) in the constants. First take \(\eps=2^{-J}\), \(J\ge1\).
Give \(x_i\) label \(j_i\) on \(2^{-j_i-1}<x_i\le 2^{-j_i}\)
for \(0\le j_i<J\), and label \(J\) on \((0,2^{-J}]\).
Group boxes into sectors by ordering the labels. Allowing all
permutations in a tie causes multiplicity at most \(k!\). In one
sector reorder the matrices so that
\[
  0=j_0\le j_1\le\cdots\le j_k\le j_{k+1}=J,\qquad
   S_s=A+\sum_{i=1}^sD_i,\quad R_s=\rk S_s\quad(0\le s\le k).
\]
Set \(S_{-1}=0\). Use the orthogonal decomposition into
\(V_s=\ran S_s\cap(\ran S_{s-1})^\perp\) for \(0\le s\le k\),
and \(V_{k+1}=\ker S_k\). Let \(\Pi_s\) be the projections and
\(r_s=\dim V_s\). On each box, uniformly in its labels,
\begin{equation}\label{eq:diag}
 \eps I+A+\sum_{i=1}^k x_iD_i
 \ \asymp\ \sum_{s=0}^{k+1}2^{-j_s}\Pi_s
 \qquad\text{in quadratic form order}.
\end{equation}
Indeed one can replace \(x_i\) by \(w_i=2^{-j_i}\) since last-bin
errors are bounded by \(\eps\sum_i D_i\lesssim\eps I\).
With \(w_0=1\),
\[
 A+\sum_{i=1}^k w_iD_i
  =\sum_{s=0}^{k-1}(w_s-w_{s+1})S_s+w_k S_k .
\]
Each \(S_s\) is comparable to projection onto its range, with constants
from a finite list of fixed matrices. Substitute these projections,
telescope on each block, and restore \(\eps I\).
The constants in this rank comparison can deteriorate with small
positive eigenvalues, as Section~\ref{sec:planes} illustrates.

Each label contributes
\(\int_{\text{bin}} x_i^{\nu-1}\dd x_i\asymp 2^{-\nu j_i}\),
including the last bin. The sector contribution to the right side
of~\eqref{eq:mixture}, after taking the root, is therefore comparable to
\begin{equation}\label{eq:shell}
 \left(\sum_j a_j^\nu\right)^{1/\nu},\qquad
 a_j=2^{-\sum_{i=1}^k j_i+\sum_{s=0}^{k+1} r_s j_s/(2p)} .
\end{equation}
A zero-rank increment gives no determinant factor. Every free label
still contributes its full bin weight. Taking the largest
sector changes the estimate by at most a fixed factor.

\subsection{Counting maximizing cuts}

Put \(u_s=j_{s+1}-j_s\) for \(0\le s\le k\). These are nonnegative
integers summing to \(J\). Counting the labels and dimensions beyond
each cut gives
\begin{equation}\label{eq:deficits}
   \log_2 a_j=\sum_{s=0}^k u_s\beta_s,\qquad
   \beta_s=\frac{N-R_s}{2p}-(k-s).
\end{equation}
Let \(b_*=\max_s\beta_s\) and let \(m_*\) count the cuts attaining it.
By~\eqref{eq:shell} the contribution of the sector is comparable to
\begin{equation}\label{eq:sector}
          2^{J b_*}(1+J)^{(m_*-1)/\nu}.
\end{equation}
For the lower estimate set all nonmaximizing \(u_s\) to zero. There
are \(\binom{J+m_*-1}{m_*-1}\) weak compositions among the remaining
coordinates. For the upper estimate fix the nonmaximizing coordinates.
The number of compositions left is no larger, and after factoring
out \(2^{J\nu b_*}\) each such coordinate contributes the summable
weight \(2^{-\nu(b_*-\beta_s)u_s}\). This includes a sector with
no free dwell times.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:rate}]
For any cut \(s\), set \(E_s=\ker S_s\). Positive semidefiniteness
makes this the intersection of the pivot and prefix kernels. The route
is eligible for \(E_s\), and only the \(k-s\) suffix visits can be
mobile. Consequently
\[
   \beta_s\le B(E_s)\le B.
\]
If \(\beta_s=B\), every suffix visit is mobile and the route is
optimal for \(E_s\). Two such cuts in increasing order give strictly
decreasing spaces, since equal dimensions would give different
\(\beta_s\) in~\eqref{eq:deficits}. Thus if \(b_*=B\), one has
\(m_*\le M\).

Conversely take a compatible chain of length \(M\) and a route attaining
all its minima. Mark in every phase a visit frozen on the largest
space. Apply the loop erasure of Lemma~\ref{lem:finite}. The marks
preserve eligibility for the whole chain and deletion cannot increase
any cost. Hence every minimum is preserved. Order the nonpivots
by listing first all visits frozen on the largest space, then the
additional visits frozen on the next space, and so on, finally listing
the remaining visits. This is an order of dwell \emph{scales}, with
no change to the chronological walk.

For each member \(E\), cut just after its frozen visits. Then
\(E\subseteq E_s\) and \(k-s=c(E)\), so
\(\beta_s\ge B(E)=B\). Equality follows, forcing \(E_s=E\) by
dimension. Distinct chain members have distinct cuts. This realizes
\(b_*=B\) and \(m_*=M\) in a single sector. The finite maxima in
Lemma~\ref{lem:finite} and~\eqref{eq:sector} now give~\eqref{eq:rate}
at dyadic times, since a strict loss in \(b_*\) dominates every fixed
power of \(J\). For intermediate times use monotonicity of
\(\op_p(\eps)\) from the semigroup law and contractivity of \(P_\eps\).
\end{proof}

\paragraph{Arithmetic of the logarithm.}
If \(p\) is irrational, \(M=1\). If \(2p=a_0/b_0\) in lowest
terms, then
\begin{equation}\label{eq:arithmetic}
 M-1\le\min\left\{\left\lfloor N/a_0\right\rfloor,
                   \left\lfloor L(2d-2)/b_0\right\rfloor\right\}.
\end{equation}
Indeed for consecutive maximizers \(E\supsetneq E'\) one has
\(\dim E-\dim E'=2p(c(E)-c(E'))\). Thus the dimension and cost drops are positive integer
multiples of \(a_0\) and
\(b_0\), respectively, in the rational case. The cost of the largest
member is at most \(L(2d-2)\) by erasing loops around one frozen
pivot per phase as in Lemma~\ref{lem:finite}. In the irrational
case the equality between the two drops is impossible.

\section{What the graph determines}\label{sec:examples}

\subsection{An edge that changes only the logarithm}\label{sec:fork}

Consider one phase of duration one in \(\R^4\) with states numbered
\(0,\ldots,4\). The diffusion matrices in order are \(I,I,P,P,0\),
where \(P\) is an orthogonal projection of rank two. Give every
displayed edge rate one and put all other entries of \(Q\), including
its diagonal, equal to zero. The two initial branches are
\[
  0\longrightarrow 1\longrightarrow4,\qquad
  0\longrightarrow 2\longrightarrow3\longrightarrow4 .
\]
We compare the entry from 0 to 4 before and after adding \(0\to3\).

\begin{figure}[tb]
\centering
\includegraphics[width=\linewidth]{figures/fork.pdf}
\caption{The dashed transition connects two ways of keeping a peak
concentrated. The graph labels give the diffusion matrices. The curves
are the exact center heights in~\eqref{eq:fork}, with and without the
extra term \(H^2/2\).}
\label{fig:fork}
\end{figure}

For \(p=1\) there are three spaces, all with deficit zero. The two
nontrivial costs for each route are
\[
\begin{array}{c|cc}
\text{route}&\R^4&\ker P\\ \hline
0,1,4&2&2\\
0,2,3,4&3&1\\
0,3,4\ \text{(added)}&2&1
\end{array}
\]
The column minima remain 2 and 1. The zero space costs nothing.
Originally \(M=2\), since the two nontrivial minima occur on different
routes. The new route realizes both and gives \(M=3\). Even if every
subspace is tested, the minimum costs for this entry are unchanged,
since each nonzero subspace has the labels of either \(\ker P\) or
\(\R^4\). In fact all input--output cost matrices agree. The only
other pair gaining a route is \(0\to3\). If \(P\) is frozen, inserting
state 2 leaves its cost unchanged. If \(P\) is mobile, neither route
to 3 from 0 is eligible.

One can see the extra logarithm without using the theorem.
Write \(H=\log(1+1/\eps)\). Every Gaussian in the mixture has its
maximum at the origin. In units of \((4\pi)^{-2}\), the three
contributions in the order of the table are
\begin{align}
 I_1&=\int_0^1\frac{w}{(w+\eps)^2}\dd w
        =H-\frac{1}{1+\eps},\notag\\
 I_2&=\int_{0<u<w<1}\frac{w-u}{(w+\eps)(u+\eps)}\dd u\dd w
        =(1+2\eps)H-2,\label{eq:fork}\\
 I_3&=\int_{0<u<w<1}\frac{1}{(w+\eps)(u+\eps)}\dd u\dd w
        =\tfrac12 H^2.\notag
\end{align}
Here \(w\) is the total duration before reaching state 4. In \(I_1\)
the two identity visits split this duration in an interval of length
\(w\). In \(I_2\) and \(I_3\), \(u\) is the duration in state 0, and
the eigenvalues of the regularized heat matrix are \(w+\eps\) and
\(u+\eps\), each twice. Splitting \(w-u\) between states 2 and 3
supplies the numerator of \(I_2\). The shortcut removes precisely this
factor. Integrating first in \(u\) yields the stated values. Thus
\((4\pi)^2\op_1(\eps)\) changes from \(I_1+I_2\) to \(I_1+I_2+I_3\).

The change of exponent persists for mass-conserving systems. Set
each diagonal rate to minus the sum of the outgoing rates at that
state. This changes the walk weights in~\eqref{eq:fork} by factors
between \(e^{-3}\) and one. The exact integrals above use the original
zero diagonal.
If \(2p\) is an integer, taking \(N=4p\) and \(\rk P=2p\) gives the
analogous change from logarithmic exponent \(\theta_p\) to \(2\theta_p\)
by Theorem~\ref{thm:rate}.

\paragraph{A direct check at a noninteger exponent.}
Take \(p=5/2,\ q=5/3,\ N=10\) and \(\rk P=5\). We verify the
two logarithmic powers directly on \(\R^{10}\), with the original
rates. Split \(z=(x,y)\) along the range and kernel of \(P\). Put
\(h_u=g_{(\eps+u)I_5}\), \(U=\int_0^1 h_u\dd u\) and
\(V=\int_0^1 u h_u\dd u\). The first route has kernel
\(J=\int_0^1 w g_{(\eps+w)I_{10}}\dd w\). For \(0<\eps<1/4\),
on the respective balls of radius \(1/2\),
\[
 U(x)\asymp(\eps+|x|^2)^{-3/2},\qquad
 J(z)\asymp(\eps+|z|^2)^{-3}.
\]
Indeed, with \(a=\eps+|\cdot|^2\), integrate over \([a,2a]\) for
the lower estimates. Above \(a\) integrate the powers \(u^{-5/2}\)
and \(u^{-4}\). Below \(a\), either \(\eps\ge a/2\), or the Gaussian
exponential is bounded by \(C_b((\eps+u)/a)^b\) for any \(b>0\).
The tails outside these balls are uniformly Gaussian.
Radial integration gives \(\norm U_q\asymp\norm J_q\asymp H^{3/5}\)
as \(\eps\downarrow0\), while
\(\norm V_q\lesssim\int_0^1 u/(\eps+u)\dd u\le1\).

The second route integrates \((w-u)h_w(x)h_u(y)\) over \(0<u<w<1\).
It is bounded by \(V(x)U(y)\). Thus the first two routes together
give order \(H^{3/5}\). The shortcut kernel \(R\) drops \(w-u\),
so the two triangles of the unit square give
\[
 R(x,y)+R(y,x)=U(x)U(y),\qquad
 \tfrac12\norm U_q^2\le\norm R_q\le\norm U_q^2 .
\]
The norm with the shortcut has order \(H^{6/5}\).

\subsection{Nearly aligned diffusion planes}\label{sec:planes}

In \(\R^3\) take one phase of length one, a single arrow \(1\to2\)
of rate one and zero diagonal. State 1 diffuses in the plane spanned
by \(e_1,e_2\) and state 2 in the plane spanned by \(e_1,v\), with
\(v=\cos\alpha\, e_2+\sin\alpha\, e_3\), \(0<\alpha<\pi/2\).
Let \(P_1,P_2\) be the orthogonal projections. They do not commute,
since their restrictions to \(e_1^\perp\) project onto distinct
nonorthogonal lines. With \(S=[e_1\ e_2\ v]\), the only route has
\[
 W(u)=uP_1+(1-u)P_2=S\diag(1,u,1-u)S^{\mathsf T},\qquad
 \det W(u)=u(1-u)\sin^2\alpha .
\]
Consequently, writing \(U_{21}^{\alpha}\) for this entry,
\begin{equation}\label{eq:planes}
 \norm{U_{21}^{\alpha}}_{1\to\infty}
   =\frac{\pi}{(4\pi)^{3/2}\sin\alpha},\qquad
 \norm{U_{21}^{\alpha}}_{p\to\infty}
   =(\sin\alpha)^{-1/p}\norm{U_{21}^{\pi/2}}_{p\to\infty}.
\end{equation}
The first formula integrates \([u(1-u)]^{-1/2}\) at the center.
Dominated convergence gives continuity there. The second follows
by changing variables by \(S\) in the density and its \(L^q\) norm.
At alignment the two projections share a frozen line of cost zero.
The entry is then unbounded for every finite \(p\). Thus a fixed list of
ranks for positive angles does not control the smoothing constant.

\subsection{Alternating mobility}

Suppose \(m+1\) consecutive phases alternate which of two communicating
states has diffusion matrix \(I\), the other having matrix zero. Both
arrows are active throughout. Let \(i_a\) and \(f_b\) be the
indicators of initial mobility of \(a\) and final mobility of \(b\),
respectively. Then
\begin{equation}\label{eq:alternate}
 c_{ba}(\R^N)=m+i_a+f_b,\qquad
 U:(L^p)^2\to(L^\infty)^2\ \text{bounded}
                    \ \Longleftrightarrow\ 2pm>N .
\end{equation}
Indeed the state at each of the \(m\) boundaries is mobile on exactly
one side. Count also the external endpoints if mobile. Whenever
both endpoints of a phase are mobile they are distinct visits, since
eligibility requires an intervening frozen visit. Conversely, for
any choice of the boundary states, travel in each phase from the
initial state to the frozen state and then to the terminal state,
omitting trivial steps. This pays exactly the endpoint charges.
Minimizing over \(a,b\) and applying Theorem~\ref{thm:test} gives
the full-system criterion. At equality the initially frozen to finally frozen entry
grows as \((1+\log(1/\eps))^{\theta_p}\).

If instead the less mobile state has the same projection of rank
\(s<N\) in every phase, only its kernel can have finite nonzero-space
cost among the tested intersections. The threshold becomes
\(2pm>N-s\). In three dimensions with one changeover and \(p=1\),
one shared direction gives logarithmic divergence while two give
boundedness.

\subsection{Repeated schedules}

\begin{cor}\label{cor:period}
Repeat a fixed period of phases. For each nonzero \(E\in\F\) draw an
edge \(i\to j\) when the one-period cost \(c_{ji}(E)\) is zero,
including loops. The full evolution maps \((L^p)^d\) to
\((L^\infty)^d\) after sufficiently many whole periods if and only if
each of these graphs is acyclic. In that case
\(d(\lfloor N/(2p)\rfloor+1)\) periods suffice.
\end{cor}
\begin{proof}
The tested spaces do not change under repetition. A directed cycle
supplies a path of zero cost for any requested length by allowing the
endpoint to vary. Conversely, in an acyclic zero-cost graph every
block of \(d\) consecutive edges of finite cost must incur at least
one unit of cost. Apply the phase composition rule of
Section~\ref{sec:algorithm} to periods and then Theorem~\ref{thm:test}.
\end{proof}

This concerns boundedness for each fixed sufficiently large number of
periods. Growth of the reaction system may prevent a constant uniform
in that number.

\section{Frequency decay and the size of the singularity}\label{sec:scalar}

Assume throughout this section that \(Q=Q_\ell\) is constant within
each phase. The comparison argument suffices for orders of growth, but
it discards coefficients. We recover them for scalar diffusivities
and then use the scalar estimate in each frequency direction.

\subsection{Short heat times}

Suppose \(D_{\ell i}=d_{\ell i} I\) with \(d_{\ell i}\ge0\), and put
\(d_\ell=\diag(d_{\ell i})\). Let \(\mu\) be the finite positive
measure obtained by pushing the weighted dwell measures
in~\eqref{eq:walk} forward under \(H=\sum_v d_v s_v\), without
regularization. The multiplier at spectral parameter \(\lambda\ge0\) for \(-\Delta\)
is
\begin{equation}\label{eq:laplace}
 F(\lambda)=
 \left[e^{T_L(Q_L-\lambda d_L)}\cdots
       e^{T_1(Q_1-\lambda d_1)}\right]_{ba}
       =\int e^{-\lambda H}\dd\mu(H).
\end{equation}
This follows by taking the Fourier transform of each Gaussian.
The homogeneous transform occurs in~\cite[preprint, (46)]{grebenkov}.
Let
\(c=c(\R^N)\). We call the visits of zero diffusivity stationary.

\begin{prop}\label{prop:heat}
If \(c=\infty\) then \(F(\lambda)=O(e^{-\delta\lambda})\) for
some \(\delta>0\). Otherwise there is a constant \(a_*>0\) such that
\begin{equation}\label{eq:leading}
 \mu([0,h])=a_*\frac{h^c}{c!}+O(h^{c+1}),\qquad
 F(\lambda)=a_*\lambda^{-c}+O(\lambda^{-c-1})
\end{equation}
as \(h\downarrow0\) and \(\lambda\to\infty\), respectively.
For \(c=0\) the spatial kernel has a point mass \(a_*\) at the origin.
\end{prop}

\paragraph{What occupation theory already implies.}
For a homogeneous finite-state Markov chain with unit mobile diffusivity
and finite cost, the
exponent in~\eqref{eq:leading} follows directly from
Sericola~\cite[Theorem 3.3, (4)]{sericola}. Uniformize at rate
\(\rho>0\) at least the largest exit rate. Conditional on \(n\)
Poisson epochs and the resulting state sequence, the \(n+1\)
spacings divided by \(T\) are uniform on the simplex. With \(m\)
mobile indices, \(0<m\le n\), the fraction of mobile time has
the \({\rm Beta}(m,n+1-m)\) law. The cases \(m=0\) and \(m=n+1\) give atoms
at zero and one. For the specified endpoints, minimize \(m\le n\)
over \emph{all} \(n\) and all sequences of positive probability.
This minimum is \(c\), since deleting virtual self-transitions
preserves eligibility and genuine walks are available. For \(0\le m\le n\) the binomial tail
for the conditional distribution starts at
\(\binom nm(h/T)^m\). Summation preserves its first nonzero degree,
since the Poisson series of these polynomials converges locally
uniformly even for complex \(h\), by the bound
\((|h/T|+|1-h/T|)^n\).

For several positive diffusivities, comparison with the smallest and
largest reduces the order to the same occupation count. For a chain having both a zero and a positive reward, the weighted
reward series in~\cite[Theorem 5.6, (21), and Corollary 5.8]{sericola}
also gives a right analytic expansion on the first reward interval
by the same binomial bound. A scalar diagonal shift and killing
extend the Markov calculation to a general phase matrix. Subtract
a constant at least as large as all column sums, send the missing
rates to a cemetery state, and restore the scalar exponential.
For fixed intermediate states, convolution adds finite leading degrees.
Summing over states then takes the minimum by positivity.
We give a direct proof to keep track of every leading weight.

\begin{proof}[Proof of Proposition~\ref{prop:heat}]
A route without a stationary visit in some phase accumulates at least
the duration of that phase times its smallest positive diffusivity.
The positive lower bounds so obtained have a positive minimum when
such routes exist. This proves the infinite-cost assertion and lets
us discard all ineligible routes for \(h\) sufficiently small.

For an eligible one-phase walk define the weight
\begin{equation}\label{eq:pathconstant}
 a(\pi)=
 \Big(\prod_{i\to j}Q_{ji}\Big)
 \Big(\prod_{v:\,d_v>0}d_v^{-1}\Big)
 \int_{\substack{\sigma_v\ge0,\ d_v=0\\ \sum\sigma_v=T}}
    \exp\Big(\sum_{v:\,d_v=0}Q_{vv}\sigma_v\Big)\dd\sigma.
\end{equation}
The integral eliminates one stationary coordinate as before. With a
single stationary visit it is evaluation. Multiply these weights over
the phases to define \(a(\pi)\) for a complete route.

For a route with \(m\) mobile visits use \(y_v=d_v s_v\) on them.
Their joint domain for \(H\le h\) has volume \(h^m/m!\) in \(y\)
for small \(h\). In each phase the remaining stationary duration is
reduced from \(T_\ell\) by \(O(h)\). Rescale its simplex to the original
one. If there are \(z_\ell\) stationary visits the Jacobian is
\((1-\delta_\ell)^{z_\ell-1}\) with \(0\le\delta_\ell\le C h\),
differing from one by at most \(C(z_\ell-1)h\). The exponent from
the diagonal changes by \(O(h)\), including all mobile terms.
The contribution is therefore
\[
 a(\pi)\frac{h^m}{m!}\left(1+O\big((1+\textstyle\sum_\ell z_\ell)h\big)\right).
\]
Write \(n=m+\sum z_\ell\). There are at most exponentially many
walks of length \(n\), each with
\(a(\pi)\le C^n/\prod_\ell(z_\ell-1)!\). The errors are summable since
\[
  \sum_{m\ge0,\ z_1,\ldots,z_L\ge1}
    \frac{C_1^{m+\sum z_\ell}(1+\sum z_\ell)}
         {m!\prod_\ell(z_\ell-1)!}<\infty
\]
by the exponential series and its first moment. Thus \(a_*\) is the sum of \(a(\pi)\)
over every eligible route of cost \(c\). It is positive. For \(m\ge c+1\) the factor
\(h^m\le h^{c+1}\) bounds the total higher-cost contribution after
summation. The second estimate follows by integrating \(\lambda e^{-\lambda h}\mu([0,h])\)
on \(h\ge0\), a formula that includes any atom at zero.
\end{proof}

\paragraph{Computing the coefficient.}
Stationary loops may be arbitrarily numerous even at the least cost.
Here is a finite matrix computation, related to graph resummations
for matrix functions~\cite{giscard}. Order stationary states \(Z\)
before mobile states \(Y\) in a phase. Put
\(D=\diag(d_i:i\in Y)\), let \(Q_{YY}^{\circ}\) have the diagonal
of \(Q_{YY}\) replaced by zero, and use a variable \(x\) to mark
mobile visits. Define
\[
 G(x)=(I-xD^{-1}Q_{YY}^{\circ})^{-1}xD^{-1}.
\]
The series of the leading path weights~\eqref{eq:pathconstant} is
\begin{equation}\label{eq:block}
 \begin{pmatrix}I\\ GQ_{YZ}\end{pmatrix}
 \exp\!\big(T(Q_{ZZ}+Q_{ZY}GQ_{YZ})\big)
 \begin{pmatrix} I&Q_{ZY}G\end{pmatrix}.
\end{equation}
Indeed a nonempty run of mobile visits is counted by the geometric
series for \(G\). The outer factors account for terminal and initial
runs. Between stationary visits one either jumps directly or takes
a mobile excursion. Expanding the exponential about the stationary
diagonal integrates exactly their ordered stationary dwell times,
including excursions returning to the same state. If \(Z\) is empty
use the zero series, and if \(Y\) is empty use \(e^{TQ}\).

Restore the original state order, multiply the phase series in the
order of~\eqref{eq:laplace}, and inspect entry \(ba\).
If \(c=\infty\) its series vanishes. Otherwise the first nonzero
coefficient occurs at degree \(c\) and equals \(a_*\).
The whole series records leading weights of individual paths. Higher
terms of \(F\) can also involve mobile diagonal rates. To compute through
degree \(c\), represent \(\sum x^j B_j\) by the block matrix
\((B_{i-j})_{0\le i,j\le c}\), with negative subscripts zero. This
preserves products modulo \(x^{c+1}\) and hence exponentials. The
first block column recovers the coefficients.

\subsection{Two different cutoffs for the same peak}

For \(1\le c<\infty\), the unregularized spatial kernel has density
\(K(x)=\int g_{HI}(x)\dd\mu(H)\). Write \(r=|x|\) near zero.
Then
\begin{equation}\label{eq:riesz}
 K(x)\sim
 \begin{cases}
 \displaystyle\frac{a_*\Gamma(N/2-c)}{4^c\pi^{N/2}\Gamma(c)}
                          r^{2c-N}, &2c<N,\\[6pt]
 \displaystyle\frac{2a_*}{(4\pi)^c\Gamma(c)}\log(1/r), &2c=N .
 \end{cases}
\end{equation}
For \(2c>N\) the kernel is continuous and bounded. To verify the
singular cases, insert \(a_*H^{c-1}\dd H/\Gamma(c)\) on a small
interval \((0,h_0]\) and substitute \(r^2/(4H)\). Integration by
parts using the first remainder in~\eqref{eq:leading} bounds the
error by a constant plus
\[
 C\int_0^{h_0} H^{c-N/2}(1+r^2/H)e^{-r^2/(4H)}\dd H .
\]
Splitting at \(H=r^2\) gives a bounded term if \(2c+2>N\),
a logarithm at equality and \(O(r^{2c+2-N})\) otherwise. All are
lower order in the singular cases. For \(2c>N\) the negative moment
of order \(N/2\) is finite, giving continuity by domination. Heat
times are bounded above, so nonzero lattice translates add a bounded
term near the origin on the torus.

In the opening example \(c=1\). The only minimum walks convert once,
before or after the changeover. Formula~\eqref{eq:pathconstant} gives
\(a_*=2e^{-2}\). Hence the spatial logarithm has coefficient
\(e^{-2}/\pi\). In contrast, at the center after a heat time \(\eps\)
we obtain
\begin{equation}\label{eq:unit}
 \op_1(\eps)=\frac{e^{-2}}{2\pi}\log(1/\eps)+O(1).
\end{equation}
Indeed integrate \(1/(4\pi(H+\eps))\) against \(\mu\) near zero.
The \(O(H^2)\) error in the distribution function gives a bounded
remainder by integration by parts. On the torus the other translates
are uniformly bounded on the centered cube for small \(\eps\).
The factor of two corresponds to a spatial cutoff of order
\(\sqrt\eps\).

\subsection{The worst frequency direction}

\begin{cor}\label{cor:sobolev}
Return to general diffusion matrices and retain the phasewise constant
rates. Put \(\kappa=\min_{E\in\F,\ E\ne0}c(E)\).
For a reachable entry and \(s\in\R\), the largest gain \(\alpha\)
for which \(U_{ba}:H^s(X)\to H^{s+\alpha}(X)\) is bounded equals
\(2\kappa\) if \(\kappa<\infty\). For \(\kappa=\infty\) the multiplier
decays at least as fast as \(C e^{-\delta|\xi|^2}\) for some
\(\delta>0\).
\end{cor}
\begin{proof}
Use the standard \(L^2\) Fourier weights
\((1+|\xi|^2)^{s/2}\), with \(\xi\in2\pi\mathbb Z^N\) on the torus.
Along a unit vector \(v\), the scalar diffusivities are
\(v^{\mathsf T}D_{\ell j}v\) at \(\lambda=|\xi|^2\).
There are only \(Ld\) forms, so on one neighborhood of \(v\)
every form positive at \(v\) stays above half its value there. Replace these by the half values and all
others by zero. Positivity in~\eqref{eq:walk} bounds the multiplier
above by this fixed scalar model. Its cost is that of the intersection
of all kernels containing \(v\), hence at least \(\kappa\).
Proposition~\ref{prop:heat} on a finite cover of the sphere proves
the upper bounds.

For finite \(\kappa\), take a minimizing space \(E\), a unit vector
\(v\in E\) and a minimizing route there. For \(\xi=Rv+O(1)\), take
its mobile times in \([R^{-2},2R^{-2}]\), restricting all frozen
times except one per phase to small fixed intervals. The remaining
frozen visits absorb the balance. Every frozen matrix annihilates
\(v\), so the total Fourier exponent is bounded in magnitude, as are
the diagonal terms. The positive contribution is at least
\(C R^{-2\kappa}\) for large \(R\). Indeed for any matrix \(D\) of a frozen visit,
\((Rv+e)^{\mathsf T}D(Rv+e)=e^{\mathsf T}De\).
Thus the bound is uniform on balls of any fixed radius, giving a
positive-measure test in Euclidean frequency space. On the torus,
round \(Rv/(2\pi)\) coordinatewise, with frequency error at most
\(\pi\sqrt N\). The Fourier weights therefore preclude
any larger gain.
\end{proof}

This gain depends only on the cheapest direction. The peak norm also
depends on how many directions remain concentrated at each scale.

\section{Scope of the criterion and checks}\label{sec:scope}

\subsection{When a graph alone loses information}

Dropping the lower bound on active rates preserves a sufficient
condition. An upper graph containing all possible transitions still
gives the upper bound by the positive comparison in
Section~\ref{sec:walks}. The converse can fail even if both rates are
positive almost everywhere.

To see this quantitatively, keep the two states and the changeover at
time one. At distance \(s=|t-1|\) take the mobile diffusivity to be
\(s^\zeta\), \(\zeta\ge0\), and the two conversion rates to be
\(s^{\omega-1}\), \(\omega>0\), with diagonal entries the negative
outgoing rates. These prescribed time profiles extend beyond the
hypotheses of~\eqref{eq:system}. They have finite integrals. For
the full evolution the exact condition is
\begin{equation}\label{eq:vanish}
        \frac{\omega}{1+\zeta}>\frac{N}{2p}.
\end{equation}

Indeed jumps follow a nonhomogeneous Poisson process with the given
rate, since it is independent of the current state. This also follows
by expanding the ordered integrals with the common survival factor
\(e^{-2/\omega}\). Put \(\gamma=\omega/(1+\zeta)\).
If there is no jump within distance \(u\) of the changeover, then one
of those half intervals is mobile throughout, accumulating at least
\(u^{1+\zeta}/(1+\zeta)\) heat time. Taking
\(u=(2(1+\zeta)h)^{1/(1+\zeta)}\) for small \(h\) gives, for every entry,
\(\mu([0,h])\le 2u^\omega/\omega=O(h^\gamma)\). The Gaussian
\(L^q\) bound is \(O(H^{-N/(2p)})\) near zero, so summing over dyadic
heat intervals proves sufficiency.

For necessity take just paths with a single jump, starting and
finishing frozen. The offset \(s\) contributes
\(H=s^{1+\zeta}/(1+\zeta)\) and weight
\(2e^{-2/\omega}s^{\omega-1}\dd s\), hence a positive constant
times \(H^{\gamma-1}\dd H\). If \(\gamma\le N/(2p)\), integrating
the Euclidean Gaussian from \(r^2\) to a fixed small heat time gives
a lower bound of order \(r^{2\gamma-N}\) when \(2\gamma<N\), and
\(\log(1/r)\) when \(2\gamma=N\). These bounds exclude \(L^q\),
including \(q=\infty\) and the equality case. The zero translate
suffices on the torus. Truncating the one-jump mixture to \(H\ge
\delta>0\) and letting \(\delta\downarrow0\) gives unbounded norms
by positivity and convolution duality. In particular, with \(N=2,\ p=1\)
and \(\zeta=0\), replacing unit rates by \(|t-1|\) restores
boundedness while preserving every almost-everywhere edge.

\subsection{Reproducible finite checks}\label{sec:checks}

All input systems are synthetic. These calculations test the
formulas on finite examples and play no role in the proofs.

\paragraph{Costs and chains.}
For every directed simple graph and mobility mask on up to three
states, we compared shortest paths with an exact rational sum over
walks. Give a frozen visit weight \(1/4\) and a mobile visit \(x/4\).
If \(W\) is the diagonal matrix of these weights and \(A\) is the
adjacency matrix with \(A_{ji}=\mathbf1_{\{i\to j\}}\), \((W^{-1}-A)^{-1}\) sums all walks. Subtract the
corresponding mobile-only inverse, embedded by zeros. Multiply the
resulting matrices for consecutive phases. For one or two phases a
minimum eligible route needs at most ten visits by loop erasure.
At \(x=1\), for a fixed starting state, each phase has total walk
weight at most \(\sum_{j\ge1}2^{j-1}4^{-j}=1/2\). For each entry
and \(0<x\le1\) the eligible sum therefore lies between
\(4^{-10}x^c\) and \(x^c\) for finite cost \(c\), and vanishes at
infinite cost. At \(x=2^{-21}\) the intervals are disjoint. All
4,674 one-phase and 2,360,324 two-phase entries agreed.

For the exponents, a separate enumeration of marked routes maximized
the pair of sector statistics in~\eqref{eq:sector} by a recurrence
over subsets of prefix visits. For each subset the last cut score is
fixed, so appending it preserves weak lexicographic order of the
previous maximum and its multiplicity. The recurrence and the
chain algorithm agreed on all 16,384 entries of a two-state, two-phase
test in dimension four with \(p=1\), using zero, identity and the two
complementary coordinate-plane projections. They also agreed on
1,080 entries from 120 seeded three-state systems with rational
diffusion factors in dimensions two through seven. A further test
compared maximal deficits over nonzero spaces with enumeration of the faces
of the dwell-time simplexes for
5,160 entries, including 151 with maximum nonzero-space deficit zero.

\paragraph{Heights and multipliers.}
In~\eqref{eq:fork} the substitutions \(\log(1+w/\eps)\) and
\(\log(1+u/\eps)\) cancel the denominators of the triangular integrals.
Midpoint quadrature with centroid evaluation on diagonal triangles,
using 1,024 subdivisions per axis, gave maximum absolute error below
\(4.45\times10^{-5}\) for the three dimensionless terms at
\(\eps=2^{-j}\), \(j=1,4,8,12,16\).

Across 45 scalar schedules, interval matrix exponentials at 208-bit
working precision compared~\eqref{eq:block} with~\eqref{eq:laplace}.
For 380 finite-cost entries the largest observed upper bound on
\(\lvert \lambda^c F(\lambda)/a_*-1\rvert\) was below
\(1.37\times10^{-7}\) at \(\lambda=2^{28}\). At \(2^{29}\) every
such entry passed a \(10^{-5}\) tolerance. The other 49 entries (19 unreachable, 30 with a positive heat gap)
had absolute values below \(10^{-100}\) at the first frequency.

Finally, in the planar unit example let \(S_R\) sum
\(F(4\pi^2|k|^2)\) over \(\norm{k}_\infty\le R\) on the unit torus.
By~\eqref{eq:leading} the slope \((S_{2R}-S_R)/\log 2\) tends to
\(e^{-2}/\pi\). Indeed the leading lattice sum reduces by Riemann
summation to the integral of \(|x|^{-2}\) over the square annulus
\(1<\norm{x}_\infty\le2\), equal to \(2\pi\log 2\) by polar
coordinates, and the summed remainder is \(O(R^{-2})\).
The computed slope at \(R=512\) was \(0.04304823\), compared with
the limit \(0.04307856\).

A second implementation checked the counts by bounded walks and
exact ranks. It used 512-bit arithmetic for scalar coefficients and
both frequency tests via uniformization, and 160 bits for the height
and Fourier checks. All 380 leading coefficient and 858 multiplier
enclosures overlapped their counterparts. Both programs use the same
inputs, some common reductions and the FLINT arithmetic library.

\section{Conclusion}

A peak can survive successive phases by changing which state carries
it. The smoothing threshold counts how many short visits are unavoidable
on each subspace. For the size of the peak at finite resolution, it
also matters whether the same route can make several of those counts
minimal. The extra edge in Figure~\ref{fig:fork} changes exactly this
information. The estimates concern finite schedules of linear systems
with spatially constant diffusion matrices. The graph alone does not
encode the behavior of vanishing transition rates near a changeover.

\section*{Provenance and availability}
Ahmet Duman directed the project, selected switching diffusion for
investigation and requested adversarial testing, literature searches,
reproducibility checks and revision. OpenAI Codex generated most of
the mathematical development and manuscript text, including the
formulation of results, proofs, examples, literature comparisons,
computational methods, programs, figures and revisions. Additional
Codex sessions challenged the arguments and performed separate
calculations. These were AI-assisted checks. No independent human
verification, external peer review or formal proof is claimed.

The proofs are self-contained. The separate archive
\texttt{Duman-switching-research-v1.zip} includes the programs, figure
source, dependencies, seeds and output. Its \texttt{README.md} gives
replay instructions. The archive was prepared with this revision
and is not part of the compilation source. No external data are used.

\end{document}